\documentclass[11pt]{amsart}
\usepackage[margin=1.08in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,booktabs,microtype,xcolor,xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Erdős Problem 257: Growing Prime-Factor Bounds with a Small Radix},pdfauthor={C. M. Hong}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\ind}{\mathbf 1}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{https://doi.org/#1}}}}
\newcommand{\LL}[1]{\log_{[#1]}}

\title[Erd\H{o}s Problem 257 with a Small Radix]{Erd\H{o}s Problem 257: Growing Prime-Factor Bounds\\ with a Small Radix}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{26 December 2026}
\def\CertificateDOI{10.5281/zenodo.25645461}
\begin{document}
\begin{abstract}
Let $A$ be an infinite set of positive integers. We prove that $\sum_{d\in A}(b^d-1)^{-1}$ is irrational at every integer base $b\ge2$ if eventually $\omega(d)\le c\sqrt{\log\log\log d}$ on $A$, for any fixed $0<c<\sqrt{2/\log 2}$. Here $\omega$ counts distinct prime factors, with no restriction on their multiplicities. We also allow arbitrary mixtures of two ranges, where the upper range can have natural density one. Both statements follow from a necessary condition for rationality at every sufficiently large scale. The construction absorbs a small integer radix into the coefficients. Separation of the evaluated monomials then allows a count with only two symbols per stage. The unrestricted problem remains open in this work.
\end{abstract}
\maketitle
\section{A necessary condition for rationality}
For an integer $b\ge2$ and an infinite set $A$ of positive integers, put $f=\ind_A$,
$F(n)=\sum_{d\mid n}f(d)$ and $S=\sum_{d\in A}(b^d-1)^{-1}=\sum_{n\ge1}F(n)b^{-n}$. The last equality follows by summing the nonnegative geometric series over the positive multiples of each $d\in A$.
Write $\omega,\Omega$ for prime factor counts without and with multiplicity respectively.
Write $\LL{j}$ for the $j$-fold iterated natural logarithm. All bounds using it concern sufficiently large arguments.

Erd\H{o}s Problem 257 asks whether $S$ must be irrational when $b=2$. We treat arbitrary infinite selections subject to a bound on the number of distinct prime factors. The bound may grow. All estimates below are asymptotic. The small radix in Section~3 gives the factor $1/2$ in the next theorem. The accompanying Lean formalization proves Theorem~\ref{main} and both parts of Corollary~\ref{easy}.

\begin{theorem}[Growing layers]\label{main}
Suppose $S$ is rational. Fix $\gamma>0$ and $\beta$ such that
\[
             \tfrac12(\log 2)\gamma^2<\beta<1 .
\]
Let $X\to\infty$ and let $K=K(X)$ be any integer tending to infinity with $K\le\LL2 X$. Put
\[
 s=\lfloor\gamma\sqrt{\log K}\rfloor,\qquad U=\exp(K^\beta),\qquad Z=X^{1/U}.
\]
For all sufficiently large $X$, given any set $\mathcal B$ of at most $Z$ primes, there exists $d\in A$, $d\le3X$, with
\[
 s<\omega(d)\le\Omega(d)\le U,\qquad
 d=c e,\quad c\le X^{1/U^2},\quad e>1\ \text{squarefree},
\]
where every prime of $e$ exceeds $Z$ and lies outside $\mathcal B$.
\end{theorem}
Starting with an empty list, one may choose at least $\lfloor Z/U\rfloor$ such exponents with pairwise coprime large parts. After $i$ choices the primes of the large parts occupy at most $iU$ places on the next list. Since $c<Z$ for large $X$, the large part of each exponent is unique.

\begin{corollary}\label{easy}
Fix $0<c<\sqrt{2/\log 2}$ and $\xi>0$. Either eventual condition on $d\in A$ suffices for irrationality at every integer base $b\ge2$.
\begin{enumerate}
\item $\omega(d)\le c\sqrt{\LL3 d}$. In particular this includes every fixed bound on $\omega$.
\item Either $\omega(d)\le c\sqrt{\LL4 d}$ or $\Omega(d)\ge(\LL2 d)^\xi$.
\end{enumerate}
\end{corollary}
\begin{proof}
Choose $c<\gamma<\sqrt{2/\log 2}$ and then $\beta$ as in Theorem~\ref{main}. In (1) take $K=\lfloor\LL2 X\rfloor$. The endpoint is allowed because the proof only uses $e^K\le\log X$ in comparing these scales. In (2) take $K=\lfloor\LL3 X\rfloor$. For either choice, $Z<d\le3X$ gives
\[
 \LL2 X-K^\beta<\LL2 d\le\LL2 X+o(1).
\]
Thus $\LL2 d\sim\LL2 X$ uniformly. In (1) we obtain $s\sim\gamma\sqrt{\LL3 d}$, whereas in (2) we obtain $s\sim\gamma\sqrt{\LL4 d}$ and $U=(\LL2 d)^{o(1)}<(\LL2 d)^\xi$. Since $\gamma>c$, a witness contradicts the relevant condition in each case.
\end{proof}

The constant $\sqrt{2/\log 2}=1.6986\ldots$ is a sufficient threshold. We make no optimality claim. In (2), the upper range has density one for $0<\xi<1$ by Hardy and Ramanujan~\cite{HR}. The two ranges still omit an intermediate set.

\paragraph{An example with unbounded factor counts.}
For each $m\ge4$, take $m$ finite disjoint sets $P_{m,1},\ldots,P_{m,m}$ of previously unused primes exceeding $\exp(\exp(\exp(m^2)))$, with $\sum_{p\in P_{m,i}}1/p\ge\log(2m)$ for every $i$. Such sets exist by divergence of the sum of prime reciprocals. Take all primes and all products of one prime from each set at any single stage $m$. Every infinite subset satisfies (1) with $c=1$, since a stage-$m$ product $d$ has $\omega(d)=m<\sqrt{\LL3 d}$.

The products added at stage $m$ alone have reciprocal sum at least $(\log(2m))^m$. They also occur frequently as divisors. Over a full period modulo the product of the stage primes, the fraction of integers divisible by no prime from $P_{m,i}$ is
$\prod_{p\in P_{m,i}}(1-1/p)\le1/(2m)$. Hence at least half the integers in that period are divisible by a stage-$m$ product. Given any cutoff, we can take the stage beyond that cutoff. The stage event is periodic, so its natural density equals its proportion in one period. Thus every positive moment of the divisor tail has lower asymptotic mean at least $1/2$. These additions satisfy neither the summability hypothesis of \cite[Corollary 7.4]{Ringer} nor the vanishing divisor-tail moment hypothesis of \cite[Theorem 9.6]{Ringer}.

\paragraph{Earlier arguments.}
The three-factor theorem \cite{T} treats arbitrary selections with $\Omega\le3$. We use the divisor removal idea of its equation~(2) and the reflection construction in its Sections~4.2--4.3. The ordered-colour theorem \cite[Theorem 2]{colors} allows an additional composite family with bounded $\Omega$ in which each prime occurs only finitely often. We impose no such finiteness condition. For the determinant method see our work on Problem 69~\cite{Hong}. Section~7.4 of our \emph{Sharp Block Maxima}~\cite{Max} concerns a separate conditional construction.

The sieve and the use of positive tails adapt \cite[Lemmas 5--6]{V}. In particular the proof of \cite[Lemma 6]{V} already extracts arbitrarily large selected exponents $a\prod_{p\in V}p$ with $a$ and $|V|$ bounded under the rationality hypothesis. Thus $\Omega(d)\to\infty$ on $A$ alone already forces irrationality. The point of Corollary~\ref{easy}(2) is that arbitrary choices in the lower range may occur alongside the upper range. Theorem~\ref{main} forces a witness between them.

We give the sieve, witness and iteration arguments below. No earlier fixed-bound irrationality theorem or assumption about simultaneous prime values is required.

\section{Sieve bounds and witnesses}
Write $\tau$ for the divisor function. Throughout let $\delta=1/200000$. Choose $P$ large, an integer $1\le N\le(\log P)^{1/10}$, and an interval of at least $P^{0.98}$ consecutive integers $u$. Put $J=\lceil100\log\log P\rceil$, $z_j=P^{\delta/(Nj^4)}$ for $1\le j\le J$. Continue with $z_{J+l}=z_J^{2^{-l}}$ until the lower endpoint falls below 2. Band $k$ consists of primes $z_{k+1}<p\le z_k$.

\begin{lemma}\label{sieve}
\emph{(i) Residue classes.} For each prime in band $k$, forbid any $r_p\le\min(Nk,p/2)$ residue classes of $u\bmod p$. The surviving subset has relative size $P^{-o(1)}$. For uniform $u$ in this subset, any fixed residue modulo any positive integer $m$ has probability
\[
             \ll 2^{\omega(m)}/m+P^{-3/4}.
\]
This part makes no assumption on sizes of affine forms.

\emph{(ii) Divisor averages.} Let $n=n_*+Wu$ with $W$ a positive integer and $y_i(j)=n+h_i(j)\in[1,3P]$ for $1\le i\le N$, $1\le j\le\sqrt P$, with fixed integer shifts. For $j\le J$ exclude divisibility of $y_i(j)$ by primes $p\nmid W$ in $(2Nj,z_j]$. This is an instance of (i). Write $y=y_i(j)$ and $g=(y,W)$. Then $\mathbb E\tau(y/g)\ll(\log P)^2$ at every depth. For $j\le J$ we also have $\mathbb E\tau(y/g)\ll \tau(g)^2 N^4 j^{10}$ with absolute constants. The factor $\tau(g)^2$ can be dropped when $(y/g,W)=1$ throughout.
\end{lemma}
\begin{proof}
In a band $\sum r_p/p\le32Nk$ since the ratio of endpoint logarithms is at most 16 and $\sum_{p\le v}(\log p)/p\le2\log v$ by summing $\lfloor v/p\rfloor\log p$ and using $\lfloor v/p\rfloor\ge v/(2p)$ for $p\le v$. In the final band use the harmonic sum up to $2^{16}$.
In the model of independent uniform residues, one for each prime, let $V_k=\prod(1-r_p/p)$ within the band, $T_k$ count hits and $\ell_k=1024Nk$. The even truncation $U_k=\sum_{r=0}^{\ell_k}(-1)^r\binom{T_k}r$ majorizes the zero-hit indicator with error at most $B_k=\binom{T_k}{\ell_k}$. We have
$\mathbb E B_k\le(32e/1024)^{\ell_k}\le2^{-k-6}V_k$ since $V_k\ge e^{-64Nk}$.
Indeed for $T_k>0$ the even truncation equals $\binom{T_k-1}{\ell_k}$. The product of the $U_k$ and the same product less $\sum_k B_k\prod_{l\ne k}U_l$ bracket the indicator. To see the lower bound, telescope the difference between the product of majorants and the product of indicators. All factors in each error term can be bounded above by their nonnegative majorants. By independence across bands and $\sum_{k\ge1}2^{-k-6}=1/64$, the expectations of the two brackets lie between $V/2$ and $2V$ for $V=\prod V_k=P^{-o(1)}$, since there are $O(\log\log P)$ bands. The same bounds use the reduced product if primes are omitted.

The number of expanded terms, including the lower bound, is at most
$(1+\#\text{bands})\prod_k(1+Nkz_k)^{\ell_k}\le P^{1/10}$. Indeed the endpoint cost is at most $6144\delta\log P$ since $\sum_{k\le J}k^{-3}+\sum_{l\ge1}(J+l)2^{-l}/J^4<6$ and $6144\delta=0.03072$, and the rest is
$O(N(\log\log P)^2\log(2N\log\log P))=o(\log P)$.
The Chinese remainder theorem costs $O(P^{-0.98})$ per term in relative size. When imposing a residue modulo $m$, omit primes of $m$, increasing the model product by at most $2^{\omega(m)}$, then divide its main term by $m$. Normalizing gives the stated bounds. This proves (i), since $P^{1/10-0.98}/V\le P^{-3/4}$ eventually.

For (ii) a prime in band $k$ can act only at $j\le\min(k,J)$ with $2Nj<p$. Each such depth costs at most $N$ classes since $p\nmid W$. Thus the counts satisfy both bounds in (i). The gcd $g=(n_*+h_i(j),W)$ is independent of $u$.

The affine form $y/g$ has coprime coefficients. Divisibility by $m$ is impossible if $(m,W/g)>1$ and specifies one class modulo $m$ otherwise. Pairing divisors about $\sqrt{y/g}$, we may double the sum through $\sqrt{3P}$. The additive errors in (i) total $O(P^{-1/4})$. The unrestricted bound follows from $2^{\omega(m)}\le\tau(m)$ and $\sum_{m\le v}\tau(m)/m\le(1+\log v)^2$.

Now suppose $j\le J$. For a prime $2Nj<p\le z_j$ with $p\nmid W$, divisibility of $y/g$ by $p$ has probability zero. Indeed all corresponding classes of $u$ were excluded. Thus we omit every $m$ containing such a prime before applying (i). For each remaining prime the local factor in the majorant is
\[
  1+\sum_{\nu\ge1}\frac{2}{p^\nu}=1+\frac2{p-1}\le(1-1/p)^{-2}.
\]
Primes of $W$ that can divide $y/g$ must divide $g$ and cost at most $3^{\omega(g)}\le\tau(g)^2$ in total. They cost nothing when $(y/g,W)=1$. The primes up to $2Nj$ outside $W$ cost at most $(2Nj)^2$, by extending the product of $(1-1/p)^{-2}$ to all integers from $2$ to $2Nj$.

For completeness, let $E(v)=\prod_{p\le v}(1-1/p)^{-1}$ for $v\ge2$. The harmonic sum gives $E(v)\ge\log v$. For $\sigma=1+1/\log v$,
\[
 \log\!\left(E(v)\prod_{p\le v}(1-p^{-\sigma})\right)
 \le 2\sum_{p\le v}(p^{-1}-p^{-\sigma})
 \le \frac2{\log v}\sum_{p\le v}\frac{\log p}{p}\le4 .
\]
The product of $(1-p^{-\sigma})^{-1}$ is at most $1+\log v$ by comparison with $\sum_{n\ge1}n^{-\sigma}$. Thus the primes above $z_j$ through $3P$ contribute at most
\[
 \left(\frac{E(3P)}{E(z_j)}\right)^2
 \ll\left(\frac{\log(3P)}{\log z_j}\right)^2
 \ll N^2j^8.
\]
Here $z_J\to\infty$ uniformly and $\delta$ is fixed. Multiplication gives the claimed $N^4j^{10}$ dependence.
\end{proof}

\begin{lemma}[Disjoint witnesses on one scale]\label{supply}
If $DS\in\mathbb Z$ for a fixed positive integer $D$, there are fixed $R,t_0$ and $\eta>0$ such that for every large $M$ and any excluded set of at most $M^{\eta/3}$ primes there exist $1\le a\le R$ and at least $M^{\eta/4}$ disjoint nonempty prime sets $V$ of size at most $t_0$ outside that set with primes in $(M^\eta,3M]$ and $a\prod_{p\in V}p\in A$.
\end{lemma}
\begin{proof}
As in \cite[Lemma 6]{V}, the tails $T(m)=D\sum_{j\ge1}b^{-j}F(m+j)$ are integers and for $m\ge1$
\[
 T(m)-T(0)=D\sum_{d\in A}\frac{b^{m\bmod d}-1}{b^d-1}\ge1 .
\]
Indeed $T(m)=b^mDS-D\sum_{i=1}^m b^{m-i} F(i)$ is integral. Summing the future multiples of $d$ gives the identity, and any selected $d>m$ makes the nonnegative sum strictly positive. Integrality gives the unit gap.
First take $R$ fixed, with $M$ sufficiently large in terms of $R$. Apply Lemma~\ref{sieve} at $P=M$ to $m\in(M,2M]$, $m\equiv0\bmod (2R+2)!$, with one row $m+j$. Up to $J$ the fixed gcd divides $j$, so the expected tail beyond $R$ is at most $O(D\sum_{j>R} b^{-j}j^{13})+o_M(1)$, using the unrestricted mean beyond $J$ with fixed modulus and $F(m+j)\le 2M+j$ beyond $\sqrt M$. The constants in the first term are independent of $R$, since $g\mid j$ gives $\tau(g)^3\le j^3$. Fix $R$ making this below $1/4$ for large $M$.

For $j\le R$ the factorial part of $m+j$ is exactly $j$ since each valuation has one spare power in the modulus. For $p\mid j$ the factorial contains both $j$ and a distinct multiple of $p$ (use $2p$ if $j=p$). The remaining part has primes above $M^\eta$ with $\eta=\delta/R^4$, hence at most $t_0=\lceil 2/\eta\rceil$ factors. The probability of a repeated prime is $O_R(M^{-\eta}+M^{-1/4})$ by summing the residue bound for squares through $3M$. Even excluding $2M^{\eta/3}$ primes costs $O_R(M^{\eta/3}(M^{-\eta}+M^{-3/4}))$. Choose an outcome free of these events and with tail less than one. If $F(m+j)\le F(j)$ for all $j\le R$, then $T(m)-T(0)<1$, impossible. Since every divisor of $j$ divides $m+j$, a strict increase supplies a selected divisor with a nonempty large part and small part $a\mid j$. Repeat $\lceil R M^{\eta/4}\rceil$ times, adding used primes to the exclusions, and pigeonhole $a$. This uses at most $M^{\eta/3}+t_0\lceil R M^{\eta/4}\rceil\le2M^{\eta/3}$ exclusions at every step. The fixed value of $a$ is common to the witnesses at this scale and may vary with $M$.
\end{proof}

\section{An integer construction with a controlled number of rows}
Assume $S$ rational and fix a positive integer $D$ with $DS\in\mathbb Z$. Choose constants
\[
  \tfrac12(\log 2)\gamma^2<\beta_0<\beta_1<\beta_2<\beta_3<\beta<1.
\]
Put $\kappa=K+1$ and
\[
 N_*=\lceil e^{K^{\beta_1}}\rceil,\quad t=\lceil e^{K^{\beta_2}}\rceil,\quad
 H=\lceil e^{K^{\beta_3}}\rceil,\qquad M=X^{1/(1000t_0t)}.
\]
Here $R,t_0,\eta$ come from Lemma~\ref{supply}. We have $M\to\infty$ and
\[
  \frac{\log Z}{\log M}=\frac{1000t_0t}{U}\to0,\qquad
  \frac{\log t}{\log M}\to0
\]
since $e^K\le\log X$. Thus $Z\le M^{\eta/3}$ and $t\le M^{\eta/4}$ eventually. Choose $t$ of the disjoint witnesses with common $a$ from Lemma~\ref{supply} excluding the given set $\mathcal B$. Write $\mathcal P$ for the union of their prime sets. Its primes exceed $Z$, and $\prod_{p\in\mathcal P}p^2\le (3M)^{2t_0t}\le X^{1/300}$ eventually. Each column will use the same pool. Reuse across columns is possible because we choose a different terminal integer for each column.

\paragraph{Small primes.}
Let the prime divisors of $W_0$ be precisely the primes $p\le 2N_{*} H$. For each let $a_p=v_p(a)$ and take $e_2=3$ unconditionally. For odd $p$ use $e_p=p+1$ when $p\mid a$ and $e_p=2$ otherwise. Thus $p\nmid e_p$. Use the least power $p^{v_p(W_0)}$ exceeding $10(R+2)(H+1)$, and impose
\[
 n_0\equiv-\kappa+p^{a_p}/e_p\pmod{p^{v_p(W_0)}} .
\]
For $1\le j\le H$, the $W_0$-supported part $a(j)$ of $n_0+j$ is fixed and $a(\kappa)=a$. For every $j$ the gcd of $n_0+j$ with $W_0$ divides the nonzero integer
\[
 \left|(2u+1)(3u+1)\prod_{p\mid a}(p^{a_p}+e_pu)\right|,\qquad u=j-\kappa .
\]
Indeed $e_p(n_0+j)$ reduces to the corresponding linear factor. This linear factor cannot vanish as an integer since $e_p>1$ is coprime to $p$. Through $H$ its absolute value is smaller than the chosen prime power, which fixes each exact valuation. For later $j$ the same product still bounds the gcd. This is $\ll_R(1+K+j)^{O_R(1)}$.

\paragraph{The recursion.}
For stages $l=1,\ldots,s$ suppress $l$ on the choices $i$. With $\Delta=W_{l-1}$ set
\[
 d_i=1+\Delta(C+U_i),\quad c_i=\Delta V_i,\quad
 h_i=d_i h-c_i,\qquad W_l=\Delta\prod_i d_i^2 .
\]
Start from $h=j$. A row is a full path of choices. Write $N_l$ for the number of choices and $N=\prod_l N_l$. We require that for \emph{each} incoming early shift ($1\le j\le K$) there are at most $N_l(K+1)^{-8}$ outputs, and that the shifts for $\kappa\le j\le H$ are distinct over rows and depths and separate from all early shifts.

\paragraph{Monomials and their number.}
Write $\alpha=1+\Delta C$. Use only the two formal symbols $\alpha_l,\Delta_l$ at stage $l$. Define sets of commutative monomials by
\[
 \mathcal M_0=\{1\},\qquad
 \mathcal M_l=\alpha_l\mathcal M_{l-1}\ \cup\
        \Delta_l\mathcal M_{l-1}\mathcal M_{l-1}.
\]
At entry to stage $l$, put $\mathcal M=\mathcal M_{l-1}$ and $d=|\mathcal M|-1$. Write $B$ for the product of all earlier $\alpha$'s, the unique member of $\mathcal M$ containing no $\Delta$. Its initial value is 1. On evaluation $B\equiv1\bmod W_0$ and every other monomial is divisible by $W_0$.

Expand a member of $\mathcal M_l$ downwards. Start with $w_l=1$. If $u_i$ of the $w_i$ factors at stage $i$ use the second branch, then the exponents of $\alpha_i,\Delta_i$ and the new width are
\[
    E_i=w_i-u_i,\qquad F_i=u_i,\qquad w_{i-1}=w_i+u_i .
\]
Thus the successive $u_i$ determine the monomial and $w_i\le 2^{l-i}$. Consequently
\[
 |\mathcal M_l|\le\prod_{r=0}^{l-1}(2^r+1)\le2^{l(l+1)/2},
 \qquad d\le K^{\lambda+o(1)},\qquad
 \lambda=\tfrac12(\log 2)\gamma^2 .
\]
The total degree is at most $2^l-1$. For a product of two members the same rule starts at width 2 and doubles the degree bound.

\paragraph{Digits and coefficient bounds.}
Use the full box of integer coefficient vectors on $\mathcal M\setminus\{B\}$, writing a vector also for its formal sum. At entry we maintain $h=jB+v$ with each coefficient of $v$ at most $R_l$ in absolute value for $1\le j\le K$. Take $R_1=1$. In dimension zero the box consists of the empty vector. Set
\[
 m=4(d+1)R_l,\qquad Q=1000(K+1)^2(m+1).
\]
For each power of two $T$ from 1 through the first at least $2K+1$, use $\lceil100\log(K+1)\rceil$ places, in all $L=O(\log^2 K)$. At each place $a'=0,\ldots,L-1$ choose independently
\[
 z_{a'}=Bx_{a'}+q_{a'},\quad 1\le x_{a'}\le T,\quad
 q_{a'}\in[-m,m]^d\cap\mathbb Z^d .
\]
Index all strings by $i$ and put
\[
 U_i=2\sum_{a'=0}^{L-1} Q^{a'}z_{a'},\qquad
 V_i=\sum_{a'=0}^{L-1}Q^{a'}\big((2K+3)Bz_{a'}-z_{a'}^2\big).
\]
The new shift is $\alpha h+\Delta(hU_i-V_i)$, so the new error is
\[
 \alpha v+\Delta\sum_{a'=0}^{L-1}Q^{a'}
       \big(2hz_{a'}-(2K+3)Bz_{a'}+z_{a'}^2\big).
\]
Each summand inside the parentheses uses exactly two old monomials. The radix is an integer coefficient. The new error has no term in $\alpha B$. For early shifts the sums of absolute coefficients of $h$ and $z_{a'}$ are at most $K+dR_l$ and $4K+2+dm$, respectively. By submultiplicativity and $\sum_{a'<L}Q^{a'}\le Q^L$ we may use
\[
 R_{l+1}=1000(K+1)^3(d+2)^2(m+R_l+1)^2 Q^L.
\]
This proves the early bounds by induction. Along a fixed path the error is affine in $j$ coefficient by coefficient, since $U_i,V_i$ are independent of $j$. For $K\ge2$,
\[
 v(j)=(2-j)v(1)+(j-1)v(2).
\]
Thus every $1\le j\le H$ has the same leading term $jB$ and all error coefficients are bounded by $3HR_l$. In particular $h\equiv j\bmod W_0$.

\paragraph{Number of rows.}
Since $d+1\le K^{\lambda+o(1)}$, the recurrence gives $\log(2R_{l+1})\ll L(\log K+\log(2R_l))$. Iterating, for some absolute $C_1$,
\[
 \log(2m)+\log(2R_l)+L\log Q
 \le(C_1L)^{s+2}\log K=K^{o(1)},
\]
because $s\log(2L)=o(\log K)$. Each place contributes $T(2m+1)^d$ choices. In particular the places with $T=2$ give $N_l\ge 2^{\lceil100\log(K+1)\rceil}$, so $N_l/2^{s+1}\to\infty$ uniformly. With the current $m,d$ at each stage,
\[
 \log N\le\sum_{l=1}^s L\log\big((4K+2)(2m+1)^d\big)
 \le K^{\lambda+o(1)}\le K^{\beta_0}.
\]
This justifies $N\le N_*$ and the advance choice of $W_0$. We make no estimate for the first $X$ at which the margin becomes effective.

\paragraph{Early shifts.}
For $1\le j\le K$ take the least $T\ge D_j=2K+3-2j$. At such a place use the involution
\[
 (x,q)\longmapsto(D_j-x,-2v-q)
\]
whenever both choices belong to the box. The $x$-fraction is $(D_j-1)/T\ge1/2$, and the overlap fraction for $q$ is at least
\[
 (1-2R_l/(2m+1))^d\ge1-2dR_l/(2m+1)>3/4.
\]
There is no fixed point since $D_j$ is odd. Replacing $z$ by $(2K+3)B-2h-z$ preserves $2hz-(2K+3)Bz+z^2$. At least $3/8$ of the choices are therefore paired, leaving at most a fraction $13/16<7/8$ of the possible outputs at this place. For each fixed input the places act independently. The output fraction is at most $(7/8)^{100\log(K+1)}<(K+1)^{-8}$.

\paragraph{Separation of evaluated monomials.}
At the start of stage $l$ let the integer $A_l\ge\Lambda=\exp(\exp(K^{\beta_3}))$ bound all earlier symbols, evaluated monomials, the modulus, the slopes and the absolute shifts through $H$. Initially $\log A_1\le\exp(3K^{\beta_3})$ suffices since $\log W_0\ll_R N_*H\log(2N_*H)$. Use the scales
\[
 B_0=A_l^{100(L+2)},\qquad P=P_l=B_0^{10^8 N_l},\qquad P_l\le C=C_l\le2P_l.
\]
At every earlier stage $k$ the same rule was used. We prove separation for any such choices. Write $\|\,\cdot\,\|_1$ for the sum of absolute coefficients after like terms are combined. Uniformly through $H$, the norms of $U_i,V_i,hU_i-V_i$ and their differences are
\[
 \ll Q^L\big(H(1+dR_l)+K+dm\big)(K+dm)<\Lambda.
\]
Indeed the logarithm of the bound is $O(K^{\beta_3})+K^{o(1)}$. All these expressions are supported on $\mathcal M$ or $\mathcal M\mathcal M$, so their absolute values on evaluation are at most $\Lambda A_l^2\le B_0$.

Take distinct formal monomials $g,g'$ both in $\mathcal M$, or both in $\mathcal M\mathcal M$. At the largest stage $k$ where their exponents differ, the widths agree by the descending rule, starting at width 1 or 2 respectively. Thus $E_k\ne E'_k$. Suppose $E_k>E'_k$. The symbols at stages below $k$ contribute degree at most $2^{s+1}$, and each lies in $[1,A_k]$. Hence on evaluation
\[
 \frac{g}{g'}\ge
 \left(\frac{\alpha_k}{\Delta_k}\right)^{E_k-E'_k} A_k^{-2^{s+1}}
 \ge P_k A_k^{-2^{s+1}}\ge\Lambda,
\]
where the last step follows from the uniform lower bound on $N_k$. In particular $B$ is the largest member of $\mathcal M$. In either set a nonzero integer linear combination with coefficient norm less than $\Lambda$ has the sign of its largest contributing monomial's coefficient. The smaller terms have total absolute value strictly less than the value of that monomial.

\paragraph{Distinct choices and retained shifts.}
Compare two different strings $i,i'$. Let $g$ be the largest monomial with a nonzero coefficient $c_{a'}$ in some difference $z_{a'}-z'_{a'}$. Choose the greatest $a_*$ with $c_{a_*}\ne0$ and exchange the strings if necessary so that $c_{a_*}>0$. We have $|c_{a'}|\le4(K+1)(m+1)$. For $\kappa\le j\le H$ the projection difference is
\[
 \sum_{a'=0}^{L-1}Q^{a'}(z_{a'}-z'_{a'})
       \big(2h-(2K+3)B+z_{a'}+z'_{a'}\big).
\]
The coefficient of $B$ in the second factor is $w_{a'}=2j-(2K+3)+x_{a'}+x'_{a'}$. With $r=2(j-\kappa)+1$ we have
\[
  1\le r\le w_{a'}\le8(K+1)r .
\]
This includes $j=\kappa$, since both digits are positive. No product using a smaller monomial in either factor can reach or exceed $gB$, as all values are positive and the factors are bounded above by $g$ and $B$. Thus the coefficient of $gB$ is $\sum Q^{a'}c_{a'}w_{a'}$. Its leading place contributes at least $r Q^{a_*}$. All lower places together have absolute value at most
\[
 \frac{32(K+1)^2(m+1)}{Q-1}\,r Q^{a_*}<\tfrac12 r Q^{a_*}.
\]
The coefficient is positive and survives evaluation by the norm bound. The same calculation with $r=w_{a'}=1$ shows that the coefficient of $g$ in $(U_i-U_{i'})/2$ is positive and survives evaluation. This proves both required separations for equal inputs and gives distinct $U_i$.

\paragraph{Choosing the offset $C$.}

Vary the \emph{integer} $C$ in $[P,2P]$. If $p\mid\Delta$ then $d_i\equiv1\bmod p$ for all $i$. Otherwise exclude
\[
        C\equiv -U_i-\Delta^{-1}\pmod p\quad(1\le i\le N_l)
\]
for $p\le P^{\delta/N_l}$. All primes through $2N_l$ divide $\Delta$, so $r_p\le N_l<p/2$ for every prime with a restriction. In every band this is admissible in Lemma~\ref{sieve}(i) with $N=N_l$, since $\log N_l\le K^{\beta_0}$ and $\log\log P\ge K^{\beta_3}$. A surviving $C$ exists. This use of the sieve concerns only residue classes in the interval of choices of $C$. We never apply its divisor bound to the labels, which can exceed $3P$.

The labels are positive, exceed one and are at most $P^2$. Their prime factors exceed $P^{\delta/N_l}=B_0^{500}$. Hence $\Omega(d_i)\le 2N_l/\delta$. A prime common to two labels would divide a nonzero $U_i-U_{i'}$ of absolute value at most $B_0$, which is impossible. Distinct incoming shifts stay distinct across all choices since $\alpha(h-h')$ dominates the difference of the two terms multiplied by $\Delta$. For equal inputs the digit argument gives the required separation or compression.

\paragraph{Growth of the modulus.}
The degree bound is $2^l-1$ and every symbol through stage $l$ is at most $P^2$. We may take $A_{l+1}=P^{20(N_l+1)(1+2^l)}$. This bounds the evaluated monomials by the degree estimate, the new modulus by the product formula and the slopes and shifts by the affine recursion. The update multiplies $\log A_l$ by at most $\exp(O(K^{\beta_1}))$. Since $sK^{\beta_1}=o(K^{\beta_3})$, the final $\log A_{s+1}$ is at most $\exp(4K^{\beta_3})$. Now
\[
 \exp(4K^{\beta_3})=o\left(\frac{\log X}{U^2}\right),
 \qquad \frac{\log X}{U^2}\ge\exp(K-2K^\beta).
\]
In particular $W_s$, the slopes, the shifts through $H$ and their differences are smaller than $X^{1/U^2}$ in absolute value. Nonzero differences remain nonzero modulo each pool prime.
\section{The determinant and the moving cutoff}
Suppose the conclusion of Theorem~\ref{main} fails along a sequence with one exceptional list $\mathcal B$ at each scale. All choices just made are for that list. Use one column for each designated row. Impose at stage $l$ the congruences $n_l\equiv c_i\bmod d_i^2$ for all choices, retaining the old class modulo $W_{l-1}$. Backwards on a path let $n_{l-1}=(n_l-c_i)/d_i$. It obeys the old class since $d_i\equiv1$ and $c_i\equiv0\bmod W_{l-1}$. Denote by $h_l$ the shift at stage $l$, by $y_l=n_l+h_l$ and by $n=n_s$ the terminal integer. Then $y_l=d_i y_{l-1}$. Through $H$ the chosen $d_i$ occurs exactly, since $d_i\mid n_{l-1}$ and $h_{l-1}\equiv j\bmod W_0$ is nonzero and smaller in absolute value than every prime of $d_i$. For another choice $i'$ at this stage reduce $y_l$ modulo each prime of $d_{i'}$. The residue is
\[
 \Delta\big((U_i-U_{i'})h_{l-1}-(V_i-V_{i'})\big).
\]
Thus either no such prime occurs, or the two outputs agree at this same input, in which case $d_{i'}$ also occurs exactly. Indeed, write the same $y_l$ as $d_{i'}((n_l-c_{i'})/d_{i'}+h_{l-1})$ and apply the same coprimality test. Later multiplications preserve these valuations. In particular all parts supported on $W_s$ are fixed across samples and columns.

In each column impose $n+h_s(\kappa)\equiv p\bmod p^2$ for every $p\in\mathcal P$ in the designated row. The separations exclude these primes elsewhere through $H$. Use
$W=W_s\prod_{p\in\mathcal P}p^2\le X^{1/200}$.
Apply Lemma~\ref{sieve} on $(X,2X]$ at scale $X$ to all terminal shifts, taking $h_s(j)$ by the same affine formula beyond $H$. Since $\log N\le K^{\beta_0}=o(K)$ and $K\le\LL2 X$, we have $N\le(\log X)^{1/10}$ eventually. The interval contains at least $X^{0.995}-1\ge X^{0.98}$ progression points. For each path, let $D_{\mathbf i}$ be the product of its chosen slopes. We have $m+1=(n+h_s(1))/D_{\mathbf i}$, so every start $m=n_0$ is positive and at most $3X$. Also $h_s(j)=h_s(1)+(j-1)D_{\mathbf i}$, with $|h_s(1)|,D_{\mathbf i}<X^{1/U^2}$. Thus terminal values are in $[1,3X]$ through $\sqrt X$.

\paragraph{Early and signal depths.}
At any depth write $w=w(j)=y_s/(y_s,W)$. For $j\le H$, exact valuations give $(w,W)=1$. Now restrict to $j\le\kappa$. Since $J\ge100K$ and $W_0$ contains every prime through $2N_*H\ge2N\kappa$, each prime of $w$ exceeds $z_\kappa=X^{\delta/(N\kappa^4)}>Z$. Uniformly over all these rows and depths, with probability $1-o(1)$ in each column, $w$ is squarefree and avoids $\mathcal B$. In fact for each position the union cost is
\[
 O\big(z_\kappa^{-1}+X^{-1/4}+ Z(z_\kappa^{-1}+X^{-3/4})\big)
\]
by the residue estimate for squares and primes, and multiplication by $N\kappa$ still gives $o(1)$. Indeed $z_\kappa=Z^{\delta U/(N\kappa^4)}$, where the exponent tends to infinity and $\log Z\ge e^{K-K^\beta}$ dominates $\log(N\kappa)$. For squares one sums $O(p^{-2}+X^{-3/4})$ over $z_\kappa<p\le\sqrt{3X}$, and each excluded prime above $z_\kappa$ costs $O(z_\kappa^{-1}+X^{-3/4})$. Primes dividing $W$ are already absent from $w$. Those in the pool were chosen outside $\mathcal B$ and all primes of $W_s$ are below $Z$. The same list $\mathcal B$ works for every row. We need a good sample for each column separately. At all such positions
\[
 \Omega(y_s)\le O_R(\log(2K))+2sN^2/\delta+t_0t+2N\kappa^4/\delta
 \le U .
\]
The terms count the small part, all labels, the pool and the rough quotient, respectively. On the good event every selected divisor of $y_s$ involving a prime above $Z$ must therefore have $\omega\le s$. Otherwise it gives the required $d$, with small part dividing $W_s$ and large part dividing the squarefree product of $w$ and the inserted primes.

At depth $\kappa$ in the designated row, $m+\kappa=a w\prod_{p\in\mathcal P}p$, giving at least $t$ distinct selected divisors by construction. The only divisors without a large prime divide $a$. The number of divisors with at most $s$ distinct primes is at most $(1+\Omega(m+\kappa))^s$, by encoding each chosen prime and its exponent by one valuation slot, in prime order and padded with zeroes. Since $s\log(1+U)=O(\sqrt{\log K}\,K^\beta)=o(K)$ we obtain
\[
 t\le F(m+\kappa)\le \tau(a)+(1+U)^s=b^{o(K)} .
\]

\paragraph{Other terms.}
At non-designated signal positions and at all $\kappa<j\le H$, $m+j=a(j)w$ with $w$ coprime to $W$. At these positions with $j\le J$, Lemma~\ref{sieve}(ii) gives $\mathbb EF(m+j)\ll \tau(a(j))N^4j^{10}\ll_R N^4 j^{O_R(1)}$, since $j\ge K+1$. For any $j>H$ the gcd $g=(y_s,W)$ satisfies
\[
 \log\tau(g)\ll_R \log(2+K+j)+sN^2+t_0t ,
\]
using the polynomial gcd bound for $W_0$ and the squared label and pool moduli. Indeed $(y_s,W_0)=(n_0+j,W_0)$ at every depth because the chosen slopes are $1\bmod W_0$. No exact valuation beyond $H$ is needed.

We bound the expected column error before imposing the good event. Count the off-diagonal signals at $\kappa$ and all later terms with weights $b^{\kappa-j}$. Put $\rho=\sqrt2/b<1$. The order of $H$ and $J$ is immaterial.
\begin{enumerate}
\item At the off-diagonal signals and for $\kappa<j\le\min(H,J)$ the total cost is $\ll_R N^5 K^{O_R(1)}$ by the preceding polynomial bound and geometric summation.
\item If $H<j\le J$, use $F(m+j)\le\tau(y_s)\le\tau(g)\tau(y_s/g)$. The logarithm of the resulting mean bound is
\[
 O_R\big(\log(2Nj)+sN^2+t_0t\big)=o(j)
\]
uniformly, since $\beta_0,\beta_2<\beta_3$. Thus the mean is at most $2^{j/2}$ and the range costs $O(Nb^\kappa\rho^H)=o(1)$.
\item For $J<j\le\sqrt X$ the unrestricted mean gives $\mathbb EF(m+j)\ll_R2^{j/2}(\log X)^2$, using $a(j)$ if $j\le H$ and the gcd bound otherwise. The cost is
\[
 \ll_R N(\log X)^2 b^\kappa\rho^J=o(1),
\]
since $\kappa\le J/100+1$, $(\log X)^2\le e^{J/50}$ and $\log N=o(J)$. The largest exponential factor occurs at $b=2$.
\item Beyond $\sqrt X$ use $F(m+j)\le3X+j$. The resulting $O_b(NXb^{\kappa-\lfloor\sqrt X\rfloor})$ tends to zero.
\end{enumerate}
The combined mean is $o(t^{1/2})$ by $\beta_0<\beta_2$. Markov's inequality and the union bound therefore give a good sample in each column with error at most $t^{1/2}$.

\paragraph{Integer divisibility.}
Form the square matrix of $T(m+K)$. Each entry equals $D/b$ times its signal count plus the similarly scaled later tail. Its columns are strictly diagonally dominant with norms at most $b^{o(K)}$. The designated count is at least $t$ and all other signals and weighted errors together cost at most $\sqrt t$ before multiplying by $D/b$. Strict dominance implies nonsingularity by applying the maximum-coordinate argument to a left null vector. By Hadamard's inequality the absolute determinant lies in $(0,b^{o(KN)}]$.

At an early depth and on a path $\mathbf i$, put
\[
 G_l(y)=G_{i_1,\ldots,i_l}(y)=
 \sum_{\substack{d\mid y\\ (d,d_{i_u})>1\ (1\le u\le l)}} f(d),\qquad G_0=F ,
\]
where each label carries its stage index implicitly. Because $y_l=d_{i_l}y_{l-1}$ with $(d_{i_l},y_{l-1})=1$, the divisors of $y_l$ coprime to the new label are precisely the divisors of $y_{l-1}$. Hence $G_{l-1}(y_{l-1})=G_{l-1}(y_l)-G_l(y_l)$. Iteration gives
\[
 F(y_0)=\sum_{l=1}^s(-1)^{l-1}G_{l-1}(y_l)+(-1)^sG_s(y_s).
\]
The last term is fixed across columns. Any divisor contributing to it uses $s$ distinct label primes, so an additional prime above $Z$ would violate the good-event conclusion. All remaining divisors are fixed by the exact valuations. For the $l$th summand fix all choices except the $l$th. The prefix fixes $G_{l-1}$ and the suffix determines $n_l$ from the terminal integer in each column. Hence the vector is constant on each fibre of the shift within this slice. There are $N/N_l$ slices, each having at most $N_l/(K+1)^8$ fibres. These partitions are independent of the column. The dimension cost over all slices is at most $N/(K+1)^8$. The weighted sum of early vectors lies in a common rational space of dimension
$r\le1+sKN/(K+1)^8=o(N)$, including one vector for all fixed contributions. Indeed at least one output is available at each stage, so $N_l\ge(K+1)^8$ and $N\to\infty$.
The recurrence
\[
 T(m+K)=b^K T(m)-D\sum_{j=1}^K b^{K-j}F(m+j)
\]
expresses each column as $b^K$ times an integer column plus an integer column in this space. Taking $r$ to be the dimension over the rationals, any expansion term with more than $r$ columns from this space vanishes. By multilinearity $b^{K(N-r)}$ divides the determinant, a contradiction. This proves Theorem~\ref{main}.

\paragraph{Scope of the conclusion.}
The proof that the remaining summand $G_s(y_s)$ is fixed uses the fact that failure of the witness conclusion excludes every selected divisor meeting all $s$ labels and using an extra large prime. For unrestricted selections these divisors can vary with the column. Even the set of all even numbers satisfies the necessary witness condition. Choose $s$ primes in $(Z^2,2Z^2]$ outside $\mathcal B$ and multiply their product by 2. There are enough choices by the prime number theorem and $2s/U=o(1)$. Thus finding the required witnesses alone cannot decide rationality.

\paragraph{A limit for these particular boxes.}
One can identify the leading constant in the size of this formal alphabet. Fix $0<\varepsilon<1$. At each step of the descending expansion choose any integer $u_i$ between $\lceil(1-\varepsilon)w_i\rceil$ and $w_i$. Each choice is realizable by taking that many of the factors on the second branch. Distinct sequences give distinct formal monomials since $F_i=u_i$. After $r$ steps the width is at least $(2-\varepsilon)^r$, and the next step has at least $\varepsilon(2-\varepsilon)^r$ choices. Thus
\[
 \log|\mathcal M_l|\ge l\log\varepsilon+
              \tfrac12 l(l-1)\log(2-\varepsilon).
\]
Taking $l\to\infty$ and then $\varepsilon\downarrow0$ gives
$\log|\mathcal M_l|\sim\tfrac12(\log 2)l^2$ by the corresponding upper bound.

Consider a construction retaining this full last box, all primes through $2N$ in $W_0$, and $W_0\le X^{1/200}$. Put $d_s=|\mathcal M_{s-1}|-1$. A single place of the last stage gives $N\ge3^{d_s}$. The prime number theorem gives $\log W_0\gg N$, so
\[
 d_s\log 3\le\log N\le\log\log X+O(1),\qquad
 s\le\left(\sqrt{2/\log 2}+o(1)\right)\sqrt{\LL3 X}.
\]
This limits the number of stages under the specified choices. It leaves open what can be achieved with different generators, a smaller set of coefficient vectors or different divisibility conditions.

\section*{Formal verification}
Lean and Mathlib v4.29.0 check Theorem~\ref{main} and Corollary~\ref{easy}(1)--(2). In the namespace \texttt{E257.Certificate}, their declarations are \texttt{growing\_layers}, \texttt{low} and \texttt{mixed}, respectively. The proofs include the sieve and the construction of the arrays. They contain no \texttt{sorry} and depend only on the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal proof makes some different intermediate choices. It groups the small primes using denominators $a+1$ and $a+2$, allows a row modulus up to $\exp(H^{14})$, bounds the diagonal by $R(U+1)^s$ and takes $M=\exp((\log X)/(1000t))$. These choices preserve the stated hypotheses and conclusions. The examples, comparisons with earlier work and discussion of optimality lie outside the formalization.

\smallskip
\noindent The source and replay instructions accompany this paper in
\ifdefined\CertificateDOI
\href{https://doi.org/\CertificateDOI}{\texttt{Erdos\_257\_Lean\_Certificate.zip}}%
\else
\texttt{Erdos\_257\_Lean\_Certificate.zip}%
\fi
. The SHA-256 digest of the archive is
\par\nobreak\smallskip
{\centering\footnotesize\ttfamily 2ccdfea18e2c7d0e79434fb16ea1ace770a33004a7170876e620fc0fbbfcca28\par}

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.

\end{document}